\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Pell equations over towers of CM fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Pell equations over towers of CM fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We transfer an integer polynomial representation from real subfields
to subrings of localised CM fields using two additional witnesses.
The fields may have unbounded degree under explicit local conditions.
Complex conjugation bounds the archimedean loss in the product
formula, and two Pell ordinates then recover the original tuple.
Using a five-witness representation over finite localisations of
the integers, we obtain one equation in nine witnesses for every
subring of a localised prime-power cyclotomic tower containing the
inverse of its tower prime.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Take the fields generated by the \(2^a\)-th roots of unity,
and allow division by five. Can the same equation work at every
level with a fixed number of unknowns? The theorem of Davis,
Putnam, Robinson and Matiyasevich~\cite{DPR,Mat} starts with
integer witnesses. Koymans and Pagano~\cite{KP22} prove
undecidability for infinite rings finitely generated over \(\Z\).
A union over all levels need not be finitely generated.
Sun~\cite{Sun21} and Sun and Xie~\cite{SX} give explicit counts
over the integers. For the numerical bounds here we use the
five-variable localisation result of~\cite[Theorem~315.3]{Full56},
which uses the mixed construction of~\cite{SX}. The transfer
theorem itself accepts any source satisfying its hypotheses.

\begin{definition}
A representation over a family of rings uses a single
integer polynomial in the input and the witnesses. For every
input \(e\in\mathbb N\), membership is equivalent to a zero
over each ring, subject to any stated nonvanishing condition.
A lift to a subring means the witnesses can be chosen there.
\end{definition}
Let \(T\subseteq S\) be finite sets of rational primes and write
\(R_T:=\Z[T^{-1}]\) and \(A_L:=\mathcal O_L[S^{-1}]\).
For an algebraic extension use the union over its finite layers.
Fix a positive nonsquare integer \(E\) and a prime \(\ell\).
Consider CM fields \(F\), with maximal real subfield \(K\)
and complex conjugation \(\sigma\), subject to two conditions.
\begin{enumerate}
\item Every ramification index over \(S\) in \(F\) is prime
to \(\ell\).
\item At each place \(v\) of \(F\) above \(S\), either \(E\)
is nonsquare in \(F_v\), or \(\sigma v=v\) and \(E\)
is square in \(K_{v|K}\).
\end{enumerate}
Neither condition concerns primes outside \(S\).
We also allow directed unions of these fields, requiring the
conditions on the finite layers.

\begin{restated}{th:fields83}
Suppose a single integer polynomial in \(e\) and \(n\ge1\)
witnesses represents a set \(D\subseteq\mathbb N\) over the
rings \(A_K\) of a family as above. One polynomial nonvanishing
condition is allowed. Suppose that affirmative inputs admit
witnesses in \(R_T\), and that the equation has positive degree
in its last witness with leading coefficient \(d(e)\) depending
only on \(e\) and nonzero for every \(e\in\mathbb N\).
Then one effective integer polynomial with \(n+2\) witnesses
and no side condition represents \(D\) simultaneously over all
\[
                        R_T\subseteq R\subseteq A_F
\]
in this family. Affirmative inputs still admit witnesses in
\(R_T\). The construction uses the input polynomials and
\(S,E,\ell\), with no degree bound or choice of field generators.
\end{restated}

Figure~\ref{fig:tower83} gives the witness count at the two
stages used in the application.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2.6em]
 {R_S:\ 5}\arrow[r,"{+2}"]&
 {A_K:\ 7}\arrow[r,"{+2}"]&{R:\ 9}
\end{tikzcd}
\caption{The first transfer uses a prime with one prolongation
in the real field. The second uses complex conjugation.}
\label{fig:tower83}
\end{figure}

For instance, take \(S=T=\{5\}\), \(F=\Q(i)\),
\(K=\Q\), \(\ell=11\) and \(E=5\). Modulo five,
\(2^2+1=5\) and \(2\cdot 2\ne0\bmod 5\).
Thus five splits and the two ramification indices are one.
At each of these places the order of \(E\) is one, so the
first local alternative holds. The last transfer replaces
the last of seven witnesses by three, giving \(6+3=9\).
The simultaneous assertion will include fields of both
\(2\)-power and \(3\)-power conductor.
\section[Descent in CM fields of unbounded degree]{A common Pell equation in CM fields of unbounded degree}
\label{sec:fields83}

A height estimate using complex conjugation removes the degree
bound in the CM case of Section~447 of~\cite{Full56}. We also allow
a specified set of denominators in affirmative witnesses. This is
useful for passing from the real cyclotomic towers to the full
cyclotomic fields, where the circle argument over the real field
does not directly apply.

Let \(T\subseteq S\) be finite sets of rational primes and write
\(R_T:=\Z[T^{-1}]\) and \(A_L:=\mathcal O_L[S^{-1}]\).
For an algebraic extension use the union over its finite layers.
Fix a positive nonsquare integer \(E\) and a prime \(\ell\).
Consider CM fields \(F\), with maximal real subfield \(K\)
and complex conjugation \(\sigma\), subject to two conditions.
\begin{enumerate}
\item Every ramification index over \(S\) in \(F\) is prime
to \(\ell\).
\item At each place \(v\) of \(F\) above \(S\), either \(E\)
is nonsquare in \(F_v\), or \(\sigma v=v\) and \(E\)
is square in \(K_{v|K}\).
\end{enumerate}
Neither condition concerns primes outside \(S\).
We also allow directed unions of these fields, requiring the
conditions on the finite layers.

\begin{theorem}\label{th:fields83}
Suppose a single integer polynomial in \(e\) and \(n\ge1\)
witnesses represents a set \(D\subseteq\mathbb N\) over the
rings \(A_K\) of a family as above. One polynomial nonvanishing
condition is allowed. Suppose that affirmative inputs admit
witnesses in \(R_T\), and that the equation has positive degree
in its last witness with leading coefficient \(d(e)\) depending
only on \(e\) and nonzero for every \(e\in\mathbb N\).
Then one effective integer polynomial with \(n+2\) witnesses
and no side condition represents \(D\) simultaneously over all
\[
                        R_T\subseteq R\subseteq A_F
\]
in this family. Affirmative inputs still admit witnesses in
\(R_T\). The construction uses the input polynomials and
\(S,E,\ell\), with no degree bound or choice of field generators.
\end{theorem}

\begin{example}
In the \(2\)-power tower take \(S=T=\{2\}\),
\(\ell=11\) and \(E=17\). At level \(a=4\) the degree
is \(2^3=8\) and the unique prime above two has
ramification index eight. We have \(17\equiv1\bmod8\),
so \(17\) is square in \(\Q_2\). The second local
alternative applies. At every higher level the index
is again a power of two and the same local root works.
Thus the transfer from seven witnesses uses nine at
every one of these levels.
\end{example}

\begin{lemma}\label{lem:mass83}
For a fixed number of coordinates there is a nonvanishing
integer polynomial \(M(\mathbf z)\) on the tuples in \(A_F\)
such that
\[
         \mu_S(M)>4\bigl(1+\textstyle\sum_i h_0(z_i)\bigr).
\]
It can be taken divisible by any fixed rational integer
\(q>3\) prime to the primes of \(S\).
Here \(h_0\) is absolute logarithmic height and \(\mu_S\)
is the normalised logarithmic mass of the numerator outside
\(S\) from Section~388 of~\cite{Full56}.
\end{lemma}

\begin{proof}
Put \(P:=\prod_{p\in S}p\). In one coordinate set \(x:=qPz^\ell\).
For an integer \(r\ge3\) take \(V:=1+x^{2r}\).
The elements \(V\) and \(x\sigma x-1\) are nonzero by
reduction at a prime of \(q\).
At a place over \(p\in S\) the order of a nonzero \(x\)
is \(e_v+\ell v(z)\ne0\) in the discrete normalisation.
Thus \(\log|V|_v=2r\log^+|x|_v\), also for \(x=0\).
At every archimedean place the CM involution acts by
complex conjugation. The reverse triangle inequality gives
\[
 |V|_v\ge \bigl||x|_v^{2r}-1\bigr|
 \ge |x\sigma x-1|_v\max(1,|x|_v)^{2r-2}.
\]
The sum of the negative parts of the logarithms of
\(|x\sigma x-1|_v\), with normalised weights, is bounded by
\(h_0(x\sigma x-1)\le2h_0(x)+\log2\). Summing and using the
product formula gives
\[
    \mu_S(V)\ge(2r-4)h_0(x)-\log2,\qquad
    h_0(x)\ge\ell h_0(z)-\log(qP).
\]
Take \(r=5\), multiply the factors \(V\), and multiply by
a sufficiently large power of \(q\). This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fields83}]
All recovery arguments take place in a finite layer.
Fix a prime \(q>3\) outside \(S\).
For \(s,y\in A_F\) with \(s^2-Ey^2=1\) and \(q\mid y\)
we first check that \(y^2\in K\).
Extend \(\sigma\) by complex conjugation to \(F(\sqrt E)\)
and put \(\lambda:=s+y\sqrt E\). The element
\(\sigma(\lambda)/\lambda\) has absolute value one at infinity
and is a unit away from \(S\). At a place of the first local
type, \(\lambda\) is a unit because the local quadratic
involution takes it to its inverse. The same applies at
the conjugate place. At a place of the second type complex
conjugation fixes each place upstairs, since it fixes both
local roots of \(E\) in the real subfield completion.
Hence the quotient is a unit everywhere. Its square is one
modulo \(q\), by \(\lambda^2\equiv1\bmod q\). As in
Lemma~447.2 of~\cite{Full56}, the norm bound \(2<q\) gives
\(\sigma(\lambda)^2=\lambda^2\), proving the assertion.

Write \(w:=dt_0\) for the last source witness scaled by
\(d=d(e)\), with monic equation as in Section~394 of~\cite{Full56}.
Write \(\mathbf z:=(w,\mathbf u)\) for the resulting \(n\)
coordinates. Let \(I(e,\mathbf z)\) be the optional nonzero
polynomial at \(t_0=w/d\) multiplied by a power of \(d\)
to clear denominators, or \(1\) if absent.
Take \(M\) as in Lemma~\ref{lem:mass83}, including \(w\)
in its arguments. Introduce the three visible witnesses
\(V,X,r\) besides \(\mathbf u\). With \(P:=\prod_{p\in S}p\), put
\[
 \begin{aligned}
 Y&:=MIV,\qquad H:=Y^2,\qquad
 b:=1+2\sum_{i=1}^n z_iH^i-2XH^{n+1},\\
 c_1&:=1+(Pd)^2,\qquad c_2:=1+(Pd c_1)^2,\qquad
 G(Z):=(1+c_1 Z)(1+c_2 Z),\\
 U&:=4(1+EY^2),\qquad J:=1+EY^2 b^2,\\
 D_0&:=d^2Y,\qquad
 Z_0:=D_0(r-\mathcal L w)-d^2G(X+w/d).
 \end{aligned}
\]
Eliminate \(w\) by taking the resultant of its monic
equation with
\begin{equation}\label{eq:terminal83}
          Z_0^4-2(U+J)D_0^2Z_0^2+(U-J)^2D_0^4=0 .
\end{equation}
All entries after clearing the displayed factors are integer
polynomials. In particular the occurrence of \(w\) in \(M\)
causes no denominator.

We specify \(\mathcal L\) and check that the resultant
recovers a root \(w\in F\). Any common root is integral
outside \(S\) in its own field. If \(Y=0\), the quartic
forces \(dX+w=-d/c_i\), impossible at a prime dividing
\(c_i\), since \(c_i>1\) is coprime to \(Pd\). Thus on
each contributing branch
\[
           r-\mathcal L w=G(X+w/d)/Y\ \pm\sqrt U\ \pm\sqrt J .
\]
Write \(H_*=1+h_0(e)+\sum h_0(u_i)+h_0(V)+h_0(X)\).
By the monic polynomial bound and the height inequalities,
\(w\) and the entire right side have heights at most
\(C H_*\) for an effective \(C\ge1\) independent of
\(\mathcal L\) and of the field degree. For example the
height of a monic root is at most \(\log2\) plus the sum
of the heights of its lower coefficients, by the local
root bounds. Use a high enough power of the multiplier
of Lemma~\ref{lem:mass83} on \(e,\mathbf u,V,X\) for
\(\mathcal L\), so that \(h_0(\mathcal L)>6C H_*\).
Subtracting a conjugate over \(F\) with \(w'\ne w\)
would give \(h_0(\mathcal L)\le4C H_*+2\log2\).
Thus \(w\in A_F\).

Now \(u=Z_0/D_0\) is integral outside \(S\) by the monic
quartic. It is nonzero since \(U-J\equiv3\bmod q\).
The elements \((u\pm(U-J)/u)/2\) square to \(U,J\),
respectively. The first divided by two and the second are
both integral outside \(S\) by their squares. Also
\(G(X+w/d)/Y\in A_F\), which forces \(w/d\in A_F\)
because both slopes of \(G\) are prime to \(d\).
Applying the Pell assertion to \(Y,Yb\) gives \(H,b^2\in K\).
As \(b\equiv1\bmod q\), we have \(b=\sigma b\).
Subtract the two digit expansions and divide by \(2H\).
A nonzero first digit difference would be divisible by
\(H\) in \(A_F\), giving
\[
         2\mu_S(M)\le \mu_S(H)
              \le h_0(z_1-\sigma z_1)
              \le 2h_0(z_1)+\log 2 ,
\]
a contradiction. Successive divisions recover every
\(z_i\in K\). Since \(Y\ne0\) also ensures \(I\ne0\),
the original representation applies in \(A_K\).

For lifting, start with witnesses in \(R_T\). A positive
power of a nontorsion ordinary Pell unit in \(\Z[\sqrt E]\)
has ordinate \(Y\ne0\) divisible by \(2MI\) in \(R_T\).
Indeed one can take it congruent to one modulo a nonzero
ordinary integer in \(2MI R_T\). Write this power as
\(s+Y\sqrt E\). Choose \(X_0\in R_T\) with
\(G(X_0+w/d)\equiv0\bmod Y\), by using a factor with unit
slope at each prime of \(Y\) outside \(T\).
For positive odd integers \(j\) put
\[
       (s+Y\sqrt E)^j=s_j+YQ_j\sqrt E .
\]
The odd-index permutation calculation of
Section~394 of~\cite{Full56} applies with \(-D\) replaced
by \(E\). In detail, for a prime \(p\notin T\) dividing
\(Y\), binomial expansion gives \(v_p(Q_u)=v_p(u)\)
for \(u>0\). The higher odd terms have excess at least
\(2i-v_p(2i+1)>0\) for \(i\ge1\). The identity
\(Q_{j+2u}-Q_j=2s_{j+u}Q_u\) preserves the order of
differences of odd indices, since \(s_{j+u}\) is a unit
there. Thus the odd indices map onto the odd classes
modulo \(Y^{2n+4}R_T\), with no parity restriction if
two is inverted. Take \(j\) with
\[
      Q_j\equiv1+2\sum_i z_i H^i-2X_0H^{n+1}
                              \pmod{Y^{2n+4}R_T}.
\]
Solving \(b=Q_j\) gives \(X\in X_0+YR_T\), since
\(2\mid Y\) in \(R_T\). Now \(V=Y/(MI)\) and
\[
       r=\mathcal L w+G(X+w/d)/Y+2s+s_j
\]
belong to \(R_T\) and give the required solution.
The count is \(n-1+3=n+2\). Finite tuples suffice
throughout, so the assertions hold over the stated unions.
\end{proof}

\begin{corollary}\label{cor:towers83}
Using Theorem~315.3 of~\cite{Full56}, the following statements hold
for every computably enumerable subset of \(\mathbb N\).
\begin{enumerate}
\item For any prime \(p\), put
\(F_p^\infty:=\bigcup_{a\ge1}\Q(\zeta_{p^a})\).
For each finite \(S\) containing \(p\), nine witnesses
suffice in one equation over all rings
\[
       \Z[1/p]\subseteq R\subseteq\mathcal O_{F_p^\infty}[S^{-1}].
\]
\item One nine-witness equation works simultaneously over all
\(\Z[1/5]\subseteq R\subseteq\mathcal O_F[1/5]\)
for all CM fields in which five is unramified and has
only one prime in the maximal real subfield.
This includes both \(F_2^\infty\) and \(F_3^\infty\)
and their finite CM layers.
\item For any fixed finite \(S\), ten witnesses suffice in one
equation over all unital subrings of
\(\mathcal O_{F_3^\infty}[S^{-1}]\).
Here positive instances have ordinary integer witnesses.
\end{enumerate}
\end{corollary}

\begin{proof}
For \(p=2\) we use the cofinal CM layers \(a\ge2\).
For (i) take \(T=\{p\}\). The prime \(p\) is totally
ramified at every level, by the Eisenstein polynomial
\(\Phi_{p^a}(Z+1)\). Thus the real layers satisfy
Theorem~394.1 of~\cite{Full56} with any prime \(\ell>\max(8,p)\)
and \(-D\) a square unit at \(p\) of order one at every
other prime of \(S\). Here and below, order one is preserved
away from the tower prime because those primes are unramified.
This gives the seven-witness source with witnesses in \(R_T\).
Choose \(E>0\) square in \(\Q_p\), of order one at all
other primes of \(S\), imposing order one at a further prime
if necessary. These choices follow by the Chinese remainder
theorem, using a unit congruent to one modulo eight for
a prescribed square unit at two. The second local alternative
applies at the unique prime over \(p\), and the first elsewhere. For (ii) take \(S=T=\{5\}\),
\(\ell=11\), \(D=1\) for the real source and \(E=5\)
for the transfer. The first local alternative applies by
the order of five, even at split primes of the CM step.
Five is unramified in both specified towers and inert
in their real subfields by Corollary~394.2 of~\cite{Full56}.

For (iii) the real tower is the cyclotomic \(\Z_3\)-extension,
so Theorem~388.2 of~\cite{Full56} gives an eight-witness source
with \(T=\varnothing\). Take \(\ell=11\).
Choose \(E>0\) of order one at primes of \(S\) other
than three, square in \(\Q_3\), and nonsquare in \(\Q\),
using one extra prime of order one if necessary.
All primes other than three are unramified in the tower,
and at three use the second local alternative.

In each case the source polynomial can be put in the
required degree form uniformly. Apply the source to the
enumerable set of codes \((e+j)^2+e\), \(e\in D_0\),
\(j\ge0\), where \(D_0\) is the set to be represented.
The codes determine \(e\) by taking the integer square
root and subtracting its square. To ensure positive
witness degree if needed, multiply by \(1+u_1^2\)
over the totally real source fields. A primitive integral
direction off the highest witness form extends to a
unimodular change of variables. Choose a single fixed
\(j\) large enough that the resulting nonzero leading
polynomial has no root at any code in use. The change
and padding preserve the indicated lifts. Apply
Theorem~\ref{th:fields83}. If an enumerable input set is
trivial, the constant equations can also be used. A
formally zero source polynomial represents the whole
input set here.
\end{proof}

For a finite list of primes \(p\), a single auxiliary prime
\(p_0\) can also be used in place of five in (ii) for all
the towers \(F_p^\infty\) on the list. Take \(p_0\)
different from the listed primes and a primitive root
modulo \(p^2\) for every odd listed \(p\), and prescribe
\(p_0\equiv3\bmod8\) if two occurs. Such primes exist by
the Chinese remainder theorem and Dirichlet's theorem.
Their powers generate the units modulo \(p^a\) up to
sign at all levels, by successive \(p\)-th powers, so
they are inert in each real layer. Use \(E=p_0\) and
choose \(D>0\) with \(-D\) a square unit at \(p_0\).

\begin{corollary}\label{cor:mixed83}
Let \(K\) be a totally real number field satisfying the
hypotheses of Theorem~394.1 of~\cite{Full56} for \(S,p_0,D,\ell\).
For each quadratic extension \(F/K\) which is not totally real,
nine witnesses suffice under Theorem~315.3 of~\cite{Full56},
simultaneously over all
\(\Z[1/p_0]\subseteq R\subseteq A_F\) with fraction field
\(F\). This includes the mixed quartic case of
Corollary~447.3 of~\cite{Full56} when the indicated prime is inverted
and the circle hypotheses hold.
\end{corollary}
\begin{proof}
Use the seven-witness source and degree preparation just
described, with \(T=\{p_0\}\). In the mixed signature case
the first Pell ordinate supplied by Lemma~447.2 of~\cite{Full56}
need not be rational. We therefore return to the signs of
\cite[(1290)]{Full56} rather than prescribing higher order digits.
We detail why the lift of Theorem~447.1 of~\cite{Full56} works
with witnesses in \(R_T\).

Choose \(b\ge1\) with \(\Z+b\mathcal O_F\subseteq R\).
Then \(R_T+b\mathcal O_F[T^{-1}]\subseteq R\).
In the notation of that proof, \(W,I,k\) are now
in \(R_T\). In Lemma~447.2 of~\cite{Full56} take \(m\)
a positive rational integer divisible by \(bc\) in \(\Z\)
and by \(bcWI\) in \(R_T\). Thus \(Y_0\in
b\mathcal O_K[T^{-1}]\). Impose the signed congruences
\(j\equiv\pm k\) only at rational primes other than \(p_0\)
under divisors of \(Y\) or \(c\), to the precision given
there. Both sign moduli are prime to \(p_0\). This still
gives \(X_0\in\Z+b\mathcal O_K\) and
\((X^2-k^2)/Y\in Y\mathcal O_K[T^{-1}]\).
The translation in \cite[(1292)]{Full56} contains \(Y_0\)
as a factor, so the terminal witness belongs to
\(b\mathcal O_F[T^{-1}]\). Recovery over \(A_F\)
is unchanged.
\end{proof}

The calculation in \path{checks/check_fields83.py} verifies
the orders of five modulo sign through levels fourteen and
ten of the two towers. For the lifting step alone, before
imposing the size condition, take \(E=5\), \(Y=4\),
\(s=9\), \(d=1\), \(z_1=3/5\) and \(X_0=0\). The
index \(2785\) works modulo \(4096\), and the exact quotient
\(G(X+z_1)/Y\) has denominator \(25\). The calculation also
tests the archimedean estimate on Gaussian inputs. These
checks concern the finite identities only. The result retains two additional witnesses
and does not give an \(n+1\) transfer.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}